\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\hypersetup{pdftitle={The Mathieu property for rational beta distributions and rational moment functions},pdfauthor={Christopher D. Long}}
\title{The Mathieu property for rational beta distributions and rational moment functions}
\author{Christopher D. Long}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Consider the product of a beta distribution of positive rational shapes and Haar measure on a torus of positive rank. We prove that the kernel of integration on radial polynomials with Laurent polynomial coefficients is Mathieu--Zhao exactly when neither shape is integral. In the positive case the angular support characterizes eventual vanishing of pure moments. We also treat normalized radial moments $R(n)$ given by a rational function over the rationals with only negative rational poles. Polynomial moments give the Mathieu property in every rank. A pole of maximum order $q$ gives counterexamples in every rank at least $q$. We give a sufficient matching criterion for balanced products and two nonvanishing tests for an example outside both classifications.
\end{abstract}

\section{Two classifications}
Averaging over a circle extracts a constant term. Averaging over a second variable can destroy the rigidity of this operation. For the uniform law on $[0,1]$, the $xz$ counterexample of \cite{xz} has vanishing pure moments and a fixed multiplier with nonzero moments of every positive order. For the arcsine law on the same interval, adjoining one more circle gives ordinary torus averaging \cite{radial}. Both laws belong to a single two-parameter family. We determine the dividing line for rational shapes.

The question is in the spirit of Zhao's integration problem \cite[Conjecture~3.2]{zhao} and the theory of Mathieu subspaces \cite{mz}. The classifications for compact connected groups \cite{compact} and for invariant functionals on reductive homogeneous spaces \cite[Theorem~1.1]{rijn} concern a different choice of functional. Here we fix the algebra and vary the radial moments.
On $A_r=\C[u,z_1^{\pm1},\ldots,z_r^{\pm1}]$ define
\[
 L_{a,b}(F)=\frac1{B(a,b)}\int_0^1 u^{a-1}(1-u)^{b-1}\CT_z F\,du.
\]
Thus $L_{a,b}(u^n)=(a)_n/(a+b)_n$, with $(a)_n$ the rising factorial.
Write $\Omega(F)$ for the angular weights with nonzero polynomial coefficient, and take the convex hull of the empty set to be empty. A kernel is Mathieu--Zhao if vanishing on all positive powers of $F$ implies vanishing on $GF^m$ for all sufficiently large $m$ for each fixed $G$.

\begin{theorem}\label{main}
Let $a,b\in\Q_{>0}$. For $r\ge1$, $\ker L_{a,b}$ is Mathieu--Zhao if and only if $a,b\notin\Z$. When both shapes are nonintegral,
\[
 L_{a,b}(F^m)=0\text{ eventually}
 \iff L_{a,b}(F^m)=0\text{ for all }m\ge1
 \iff 0\notin\conv\Omega(F).
\]
For $r=0$ the kernel is always Mathieu--Zhao, with no nonzero polynomial having eventually vanishing moments.
\end{theorem}

Our second result, Theorem~\ref{rational}, applies to a linear functional $L$ specified by
\[
 L(u^nz^\mu)=\mathbf1_{\mu=0}M_n,\qquad M_n=R(n),\quad R(0)=1.
\]
When all poles are negative rational numbers, their maximum order gives a sufficient torus rank for failure. In particular, a single integral beta shape already puts us in the simple-pole case. After reflection we can write $b=B\in\Z_{>0}$ and
\[
 \frac{(a)_n}{(a+B)_n}=\frac{(a)_B}{(a+n)_B}.
\]
We give a shorter direct witness first, since it identifies the first surviving marked coefficient exactly. For nonintegral shapes we reduce the parameters modulo primes, then realize the reduced moments by periods on products of curves. The reduction extends to several beta factors sharing a single radial exponent.

\section{Integral shapes}
By reflection assume $b=B$ is a positive integer and write $a=h/d$ with $h,d$ positive integers. Set $P=1+z$ and
\[
 f=z^{-1}P(1-uP^d),\qquad N=h+d(B-1),\qquad F=f^N,\quad G=z^{-B}.
\]
We claim for every $n\ge N$ that
\[
 L_{a,B}(f^n)=0,\qquad
 L_{a,B}(G f^n)=\frac{(-1)^n d^{n+B}B(n+1,B)}{B(a,B)}\ne0,
\]
where $B(x,y)$ denotes the beta function. Indeed the radial integral before taking coefficients, omitting normalization and $z^{-n}$, is
\[
 I_n=P^n\int_0^1u^{a-1}(1-u)^{B-1}(1-uP^d)^n\,du.
\]
For small positive real $z$ put $v=uP^d$. Split the resulting integral at 1. The first part is
\[
 \sum_{j=0}^{B-1}(-1)^j\binom{B-1}j P^{n-h-dj} B(a+j,n+1),
\]
a polynomial of degree less than $n$. With $\delta=P^d-1$ the second part equals
\[
 (-1)^nP^{n-h-d(B-1)}\delta^{n+B}
 \int_0^1(1+\delta t)^{a-1}(1-t)^{B-1}t^n\,dt.
\]
Its first term has degree $n+B$ and the stated nonzero coefficient. These are identities of germs at zero. Extracting degrees $n$ and $n+B$ proves the claim. Taking $n=Nm$ supplies a witness for every $m\ge1$.

\section{Radial polynomials}
Consider a functional $L$ taking angular constant terms and applying
\[
 M_n=\prod_{i=1}^k\frac{(\alpha_i)_n}{(\beta_i)_n},
 \qquad \alpha_i,\beta_i>0,\quad k\ge1.
\]
\begin{lemma}\label{one}
If $\Delta=\sum_i(\beta_i-\alpha_i)>0$, no nonzero polynomial in $u$ has eventually vanishing moments.
\end{lemma}
\begin{proof}
The germ $S(w)=\sum_{n\ge0}M_n w^{-n-1}$ is $w^{-1}H(1/w)$, where
$H(x)=\sum M_n x^n$. With $\theta=x\,d/dx$ the recurrence gives
\[
 \left[\theta\prod_i(\theta+\beta_i-1)
 -x(\theta+1)\prod_i(\theta+\alpha_i)\right]H=0.
\]
This is the generalized hypergeometric equation \cite[Eq.~16.8.3]{dlmf}. At infinity the exponents in $1/x$ are $1,\alpha_i$. At $x=1$ they are $0,\ldots,k-1,\Delta-1$.
Indeed, writing $y=x-1$, the top two derivative coefficients start with $-y$ and $\Delta-k-1$, giving the indicial factor
$\rho(\rho-1)\cdots(\rho-k+1)(\Delta-1-\rho)$.
Thus at every finite point $w_0$ each continued branch of $S$ on a small sector is $O(|w-w_0|^{-1+\epsilon})$ for some $\epsilon>0$, absorbing any logarithms by decreasing $\epsilon$.

For a nonconstant polynomial $P$ and large $\tau$, partial fractions give
\[
 \sum_{m\ge0} L(P^m)\tau^{-m-1}
 =\sum_{P(w)=\tau}\frac{S(w)}{P'(w)}.
\]
For example integrate $S(w)/(\tau-P(w))$ around a fixed large circle inside all the roots and divide by $2\pi i$. Continue along a path avoiding critical values and $P(0),P(1)$ to a punctured sector at zero. Near a root of multiplicity $e$ of $P$, each term is $O(|\tau|^{-1+\epsilon/e})$. The sum cannot be a polynomial in $1/\tau$ with coefficient 1 at $\tau^{-1}$. Nonzero constants are immediate.
\end{proof}

\section{Small shapes and products}
We adapt the compactification and period method of \cite[Sections~3--5]{dvdk}. The restriction on the sums of the shapes guarantees that the forms have at worst simple poles. The following section removes this restriction in the one-factor case.
\begin{lemma}\label{small}
Suppose $0<\alpha_i<\beta_i\le1$ are rational. For the product moments above, eventual vanishing implies $0\notin\conv\Omega(F)$.
\end{lemma}
\begin{proof}
Suppose the hull contains zero. Keep just the terms on its smallest face containing zero. This preserves all constant terms of powers by the supporting hyperplane property. Use a basis of the lattice generated by the surviving weights. Now zero is interior in dimension $r$, possibly reduced. Dimension zero follows from Lemma \ref{one}, and the case of $F$ independent of $u$ follows from the Laurent theorem \cite{dvdk} applied to a sufficiently high power (or its generating function theorem). Assume $r>0$ and $\deg_u F>0$.

\emph{The compact cycle.}
Take $a_i=\alpha_i$, $b_i=\beta_i-\alpha_i$, and use the smooth projective Fermat curves $C_i$ with $x_i^{d_i}+y_i^{d_i}=1$, where $d_i$ clears both denominators. Write $u_i=x_i^{d_i}$. The differential
\[
 \eta_i=u_i^{a_i-1}(1-u_i)^{b_i-1}\,du_i
\]
uses the indicated roots on the curve. Its orders over $0,1,\infty$ are respectively $d_i a_i-1,d_i b_i-1,d_i(1-a_i-b_i)-1$. It is holomorphic at finite points with at worst simple poles at infinity. Lift the interval on the positive sheet and apply $(1-\sigma_x)(1-\sigma_y)$ where the two deck transformations rotate the respective coordinates by a primitive $d_i$th root. This kills the boundary. Integration of $u_i^n\eta_i$ on this cycle is $B(a_i+n,b_i)$ times the same nonzero factor for every $n$, by the two characters.

On $X=\prod C_i\times(\mathbb P^1)^r$ set
\[
 f=F(\prod u_i,z),\qquad
 \omega=\bigwedge_i\eta_i\wedge\bigwedge_j dz_j/z_j .
\]
Here and below the differential on the product denotes its pullback to any resolution. The product cycle $\Gamma$ with unit circles has $\int_\Gamma\omega\ne0$ and normalized moments $L(F^m)$. It is null homologous in $X$ since one circle bounds there. We may perturb the curve cycles to miss the finitely many points over $0,1,\infty$, preserving the periods.

\emph{Poles on a resolution.}
Resolve the map $f:X\dashrightarrow\mathbb P^1$ by principalizing the base ideal of its numerator and denominator after removing any common divisor \cite[Theorem~1.0.1]{wl}. The resulting map $Y\to X$ between smooth projective varieties is an isomorphism over the open set where the ideal is the unit ideal, in particular near the cycle. The ratio defines a morphism $Y\to\mathbb P^1$. We verify directly that every pole of the pulled back form lies over infinity. This is the step where allowing several curve factors requires care.

Let $E$ be a prime divisor upstairs. Near a general point of its center downstairs, write the form as a regular factor times
\[
 \frac{dx_1}{x_1}\wedge\cdots\wedge\frac{dx_j}{x_j}
 \wedge dt_1\wedge\cdots\wedge dt_{N-j},
 \qquad N=\dim X.
\]
Here the $x_i$ are local equations of the polar components through the center, drawn from $z_k^{\pm1}$ and the inverse first coordinates on the Fermat curves at polar infinity points. The $t_i$ complete these to local algebraic coordinates. With $s$ a uniformizer at $E$, write $x_i=s^{w_i}U_i$ with $U_i$ units. Only one copy of $ds/s$ can occur. Thus every pole is simple and a pole requires $w\ne0$.

Suppose $E$ is polar. Choose an integral basis of $\Z^j$ with first vector pairing with $w$ to give the positive gcd of its entries and remaining vectors $b_2,\ldots,b_j$ spanning its integral kernel. The corresponding monomial change of logarithmic differentials has determinant $\pm1$. The nonzero residue is therefore a nonzero multiple of the wedge of $d\log(U^{b_i})$ for $2\le i\le j$ and the $dt_k$, restricted to $E$. These $N-1$ functions $U^{b_i},t_k$ are algebraically independent in the residue field, by the differential criterion in characteristic zero. In particular the center has dimension at least $N-j$ and dominates a component of the polar intersection. Its function field is algebraic over the field generated by the $t_k$. Hence the $U^{b_i}$ remain algebraically independent over that function field.

Write $v$ for the vector of orders of the angular coordinates along $E$, and $-D$ for the order of $\prod u_i$. Since the center is generic in a polar stratum, $D\ge0$, and $(v,D)\ne0$. We claim
\[
 \operatorname{ord}_E f=
 \min_{[u^nz^\mu]F\ne0}(v\cdot\mu-Dn).
\]
In the polar coordinates each summand is a Laurent monomial times a unit from the remaining factors. For equal orders, dividing through by one monomial expresses distinct exponent differences as distinct Laurent monomials in the independent $U^{b_i}$. For identical polar exponents, the remaining torus variables distinguish different angular weights. If a radial pole occurs then its exponent determines $n$ as well, since $u_i$ is exactly a negative power of the chosen coordinate. Otherwise $\prod u_i$ is nonconstant on the stratum and independent of the remaining torus variables. Thus no lowest-order sum cancels. When $v\ne0$ the minimum is negative by angular interior. When $v=0$ it is negative by positive radial degree. This proves the claim about the location of the poles.

\emph{The period obstruction.}
On the resulting compact smooth manifold $Y$, $\Gamma$ still bounds. Indeed the resolution is an isomorphism near $\Gamma$, and its Poincaré dual upstairs is the pullback of the zero class downstairs, by naturality of the Thom class. More explicitly, represent the curve cycles by sums of smooth embedded loops in the open curves. Each product with the circles bounds downstairs and the inverse image is transverse and unchanged, so its dual pulls back. Write $f,\omega$ also for their lifts. For regular large $\tau$ the form $\omega/(\tau-f)$ is holomorphic off $f^{-1}(\tau)$ since the reciprocal cancels each simple pole. By the residue formula applied to a bounding chain transverse to the fiber,
\[
 J(\tau)=\frac{\int_\Gamma\omega/(\tau-f)}{\int_\Gamma\omega}
 =\sum_{m\ge0}L(F^m)\tau^{-m-1}
\]
is a constant multiple of a period of $\omega/df$ on the fiber. This follows by excising a tube around the intersection and applying Stokes. The intersection cycles vary locally by homology transport. For a chain one chooses transversality also on the faces, so the internal boundaries cancel. Continue to a ray approaching zero avoiding the finite set of critical values. The period has a bounded primitive along the ray by \cite[\S5, Lemmas 8--9]{dvdk}. Their argument uses properness and holomorphy of $\omega$ over finite values: transport a fiber cycle toward the central fiber by a finite-volume semianalytic chain, and integrate $\omega$ over the truncated chain to obtain the primitive. If zero is regular the period is already bounded. Eventual vanishing would make $J$ a polynomial in $1/\tau$ with coefficient 1 at $\tau^{-1}$, which has no bounded primitive there. This contradiction proves the lemma.
\end{proof}

\section{Reduction and matching}
For the arithmetic background to the change of parameters and the counting of Pochhammer factors, see \cite{dr,q}. We include the full calculation since the order of tied residues matters.
Write $\langle x\rangle$ for the representative modulo 1 in $(0,1]$.
\begin{theorem}\label{match}
Let $\alpha_i,\beta_i$ be positive rationals with common denominator $d$. Suppose some $l$ prime to $d$ permits a pairing such that
\[
 A_i=\langle l\alpha_i\rangle\le B_i=\langle l\beta_i\rangle,
\]
with at least one strict inequality and with $\alpha_i\ge\beta_i$ at each tie. Then the three vanishing conditions of Theorem \ref{main} are equivalent for the product functional, and its kernel is Mathieu--Zhao.
\end{theorem}
\begin{proof}
For $p$ large with $pl\equiv1\bmod d$, the unique multiple of $p$ among $x+j$ for $0\le j<p$ occurs at $j=p\langle lx\rangle-x$. In each pair this position for the numerator precedes or equals that for the denominator. For any fixed $H$, up to index $Hp$ no factor has valuation exceeding one for large $p$, by clearing denominators. Thus all moments through that bound are $p$-integral. In a full block the nonmultiples multiply to $-1$ modulo $p$, while the multiples after division by $p$ are $A_i+j$ and $B_i+j$ in block $j$ starting at $jp$. Therefore
\[
 M_{np}\equiv M'_n=\prod_i(A_i)_n/(B_i)_n\pmod p
 \qquad(0\le n\le H).
\]
The tied factors cancel on the right.

Suppose $L(F^m)=0$ eventually. For each fixed $m\ge1$ put $R=F^m$ and take $H=\deg_u R$ for nonzero $R$. We claim $L'(R)=0$, where $L'$ uses $M'_n$. Otherwise specialize its coefficients to algebraic numbers keeping $L'(R)$ nonzero, by taking a closed point of the finitely generated $\Q$-algebra of coefficients with this value inverted. All relations $L(R^p)=0$ for large $p$ persist. Reduce at places over the indicated primes, infinitely many by Dirichlet (or cyclotomic Chebotarev \cite[Theorem~25.9]{cheb}), excluding finitely many for coefficient integrality and the unit condition on $L'(R)$. Frobenius and integrality yield
\[
 0=L(R^p)\equiv \sum_n ([u^nz^0]R)^p M'_n
 \equiv L'(R)^p\ne0
\]
in the residue field, since the $M'_n$ are rational. Thus all positive moments vanish for $L'$ on the original $F$. Lemma \ref{small} applies after removing ties. Conversely strict separation by a linear functional forces zero angular constant term for every positive power and eventually after multiplication by any fixed $G$, since the weights of $G$ are bounded.
\end{proof}

\begin{proof}[Completion of Theorem \ref{main}]
If both shapes are nonintegral put $x=\langle a\rangle$, $y=\langle b\rangle$. When $x+y\le1$, take $l=1$ to obtain $x<x+y$. Otherwise take $l=-1$ to obtain $1-x<2-x-y$. Apply Theorem \ref{match} to $(a,a+b)$. Section 2 handles integral shapes in positive rank, and Lemma \ref{one} applies in rank zero since $\Delta=b>0$.
\end{proof}

For a product of positive rational beta laws with both shapes nonintegral in each pair and $\langle a_i\rangle+\langle b_i\rangle\le1$ for each $i$, one may take $l=1$ throughout. The moments are those of the product of independent variables, evaluated at the same exponent.

\section{Rational functions of the index}
In this section take $L(u^nz^\mu)=\mathbf1_{\mu=0}R(n)$. The counterexample uses one independent Laurent variable for each order of a worst pole. Their binomial coefficients supply enough zeros to cancel the denominator in an alternating finite difference.
\begin{theorem}\label{rational}
Suppose $M_n=R(n)$ with $R\in\Q(X)$ and $R(0)=1$, all its poles being negative rationals. If $R$ is polynomial, the kernel is Mathieu--Zhao in all ranks. If $R$ has poles and their maximum order is $q$, the kernel fails to be Mathieu--Zhao in every rank $r\ge q$.
\end{theorem}
\begin{proof}
If $R$ is polynomial, $L$ applies $R(u\partial_u)$ before evaluation at $u=1$ and angular averaging. Assume eventual vanishing. For fixed $m\ge1$, reducing $L(F^{mp})$ modulo large primes gives $(\CT F(1,z)^m)^p$, since $R(pj)\equiv1$. If this constant term were nonzero, specializing with its inverse adjoined as above gives a contradiction. Thus by \cite{dvdk} the weights of $F(1,z)$ are strictly separated from zero, unless it vanishes identically. In expanding $GF^m$ at $u=1$ through degree $\deg R$, all but boundedly many copies of $F$ contribute their value at 1. The remaining weights range over a fixed finite set, so the angular constant term vanishes eventually in every retained degree. If $F(1,z)=0$ the retained coefficients themselves vanish eventually.

Now let the poles be $-h_i/d$ with distinct positive integers $h_i$, and write $h=\min h_i$, $a=h/d$. Set $K=q+1$, $P=\prod_{i=1}^q(1+z_i)$ and
\[
 f=\frac{P}{z_1\cdots z_q}(1-uP^d)^K,\qquad G=(z_1\cdots z_q)^h.
\]
For $n$ large and $j=0,h$, the moment with multiplier $(z_1\cdots z_q)^j$ is
\[
 \sum_{l=0}^{Kn}(-1)^l\binom{Kn}l R(l) B_j(l),
 \qquad B_j(X)=\binom{n+dX}{n-j}^{q}.
\]
For $j=0$ all poles cancel once $n\ge\max h_i$. The polynomial degree is at most $qn+\deg\operatorname{num}R<Kn$ eventually, so the difference vanishes. For $j=h$ the same cancellation holds except at $-a$. The polynomial part again disappears.

Let $m$ be the pole order at $-a$ and $A(t)=t^mR(-a+t)$, so $A(0)\ne0$. By partial fractions the marked sum is exactly
\[
 [t^{m-1}]\,A(t)\prod_{i=1}^{n-h}(1+dt/i)^q
 \frac{(Kn)!}{\prod_{l=0}^{Kn}(a+l-t)}.
\]
Indeed the last factor is $\sum_l(-1)^l\binom{Kn}l/(a+l-t)$ by residues. Divide it by its positive value at zero. The logarithm of the two normalized products has linear term $((qd+1)\log n+O(1))t$ and each higher fixed coefficient is bounded by convergence of the reciprocal power sums. The displayed coefficient after normalization is therefore asymptotic to
\[
 A(0)\frac{((qd+1)\log n)^{m-1}}{(m-1)!}.
\]
This includes $m=1$. Thus the marked sum is nonzero eventually. Taking $F=f^N$ with $N>\deg\operatorname{num}R+\max h_i$ makes every positive pure moment vanish.
\end{proof}

\begin{corollary}
For $M_n=(\alpha_1)_n(\alpha_2)_n/((\beta_1)_n(\beta_2)_n)$ with positive rational parameters, $M_n$ is a rational function of $n$ exactly when the two parameter multisets agree modulo $\Z$. In that case, for $r\ge2$ the kernel is Mathieu--Zhao exactly when no denominator survives cancellation in $R$.
\end{corollary}
\begin{proof}
A rational solution has consecutive ratio $R(X+1)/R(X)$, so each congruence class of its divisor at finite points has total order zero. Conversely pair the congruent parameters. Each ratio $(a)_n/(a+j)_n=(a)_j/(a+n)_j$ for positive integral $j$ gives only simple negative rational poles, and reversing it gives a polynomial. Thus pole order is at most two.
\end{proof}

In particular $M_n=1/(n+1)^2$ fails in rank two, with $f=P(1-uP)^3/(z_1z_2)$ and $G=z_1z_2$. Here one can take $F=f$ itself. Writing $H_j=\sum_{i=1}^j1/i$, the coefficient formula gives
\[
 L(f^n)=0,\qquad L(Gf^n)=\frac{2H_{n-1}+H_{3n+1}}{3n+1}\quad(n\ge1),
\]
since the two normalized products have logarithmic derivatives $2H_{n-1}$ and $H_{3n+1}$ at zero. This is the law of the product of two independent uniform variables, with density $-\log u$.

The argument leaves open rank one for double poles. Also the angular characterization can fail even in the polynomial case. For $R=1$ evaluation at $u=1$ kills every power of $u-1$.

\section{Nonvanishing tests at denominator five}
Set
\[
 M_n=\frac{(1/5)_n(4/5)_n}{(2/5)_n(8/5)_n}.
\]
Multiplication of the parameters by any unit modulo five gives two disjoint fractional lists, both of sum one. Thus neither sorted list dominates the other. Theorem~\ref{match} does not apply, and the preceding corollary excludes a rational function of the index. We give partial tests for this example. They do not classify its kernel.

\begin{lemma}\label{record}
For $p\equiv1\bmod5$ prime and $e\ge1$ put $n_e=3(p^e-1)/5$. Then
$v_p(M_{n_e})=-e$ and $v_p(M_n)>-e$ for $0\le n<n_e$.
For $p\equiv3\bmod5$ sufficiently large, the first negative valuation is $-1$ at $(p-3)/5$.
\end{lemma}
\begin{proof}
For $q=p^i\equiv1\bmod5$, the first hits of multiples of $q$ by the four rising products occur at lengths
\[
 (q-1)/5+1,\quad 2(q-1)/5+1,\quad 3(q-1)/5,\quad 4(q-1)/5+1
\]
in the order numerator, denominator, denominator, numerator. Each complete block of length $q$ balances. At level $i$ the contribution is at least $-1$ and first attains it at $n_i$. Since $n_e\equiv n_i\bmod p^i$ for $i\le e$, the assertion follows. Higher levels contribute zero in this range. For $p\equiv3\bmod5$ the factor $8+5j=p$ is the first hit among all four progressions, at length $(p-3)/5$.
\end{proof}

Suppose zero belongs to the angular hull. Let $D$ be the maximum radial degree above angular zero in the Newton polytope of $F$. By linear programming duality there exists $\lambda$ such that $n+\lambda\cdot\mu\le D$ on its support. Write $T(z)$ for the sum of equality terms after setting $u=1$. No terms collide since $\mu$ determines $n$ there. Whenever $mD$ is integral,
\[
 [u^{mD}z^0]F^m=\CT_z T^m,\qquad [u^jz^0]F^m=0\quad(j>mD).
\]
Consequently at $mD=n_e$ a nonzero reduction of $\CT T^m$ forces $L(F^m)\ne0$ if the coefficients are integral at the chosen place. The same applies at the second threshold of Lemma \ref{record}.

\begin{theorem}\label{simplex}
Suppose the weights of $T$ are affinely independent. Let $k_i$ be their primitive nonnegative integral balancing multiplicities, $k=\sum k_i$ and $H=kD$. Then $L(F^m)\ne0$ infinitely often in each of the following cases:
\begin{enumerate}
\item $D\ge3/5$,
\item $D\ge1/5$ and $3\nmid H$.
\end{enumerate}
In particular this holds for any positive radial degree with a single highest-degree monomial of angular weight zero, regardless of the lower terms.
\end{theorem}
\begin{proof}
The barycentric coordinates of zero are unique and rational, and $H$ is the integral sum of the corresponding degrees with multiplicities $k_i$. At $m=tk$ the top coefficient is a single term
\[
 \frac{(tk)!}{\prod_i(tk_i)!}\prod_i c_i^{tk_i},
\]
with $c_i$ the face coefficients. Specialize the finite coefficient algebra over $\Q$ to a number field, keeping all coefficients of the support nonzero by adjoining their inverses. Every vanishing identity persists, and all these coefficients are units at all sufficiently large primes.

In the first case take $p\equiv1\bmod 5H$, $t=3(p-1)/(5H)$. In the second take $p\equiv3\bmod5H$, $t=(p-3)/(5H)$. Dirichlet supplies infinitely many primes in either indicated progression. In both cases $tk<p$, so the multinomial is a unit and the corresponding record applies.
\end{proof}

\begin{theorem}\label{finite}
Suppose $D>0$. Fix a prime $p\equiv1\bmod5$ with $b=3(p-1)/(5D)$ integral and a reduction of the coefficient ring to $\mathbb F_p$. Let $P=\conv\operatorname{supp}T$ in the angular lattice and let $V$ be the space over $\mathbb F_p$ of Laurent polynomials supported in $bP/(p-1)$. Define
\[
 C(S)=\Lambda_p(S\bar T^b),\qquad
 \Lambda_p\Big(\sum c_jz^j\Big)=\sum c_{pj}z^j .
\]
Write $s=\dim V$. If $\CT C^e(1)\ne0$ for any $s\le e<2s$, then $L(F^m)\ne0$ infinitely often.
\end{theorem}
\begin{proof}
The support estimate $(bP/(p-1)+bP)/p=bP/(p-1)$ makes $C$ an endomorphism, and $0\in P$. With $m_e=b(1+p+\cdots+p^{e-1})$, Frobenius and extraction of multiples of $p$ give
\[
 \CT \bar T^{m_e}=\CT C^e(1).
\]
Indeed $\Lambda_p(S(z)U(z^p))=\Lambda_p(S)U(z)$. This is the usual Cartier calculation for Laurent constant terms \cite{mv,ry}. The map is invertible on $\operatorname{im} C^s$, so a nonzero output there recurs infinitely often by finiteness. Conversely $s$ consecutive zeros there force all later outputs zero by Cayley--Hamilton. For a nonzero output multiply the moment by $p^e$ before reducing. By Lemma \ref{record} only the top coefficient survives. This uses just a ring map on the coefficients with the finitely needed prime-to-$p$ integer denominators inverted.
\end{proof}

For example, if the only lattice point of $3P/(5D)$ is zero, the test is scalar. At $p=11$, $D=1$, $T=1+z+z^{-1}$, the sixth constant term is $141\equiv9\bmod11$. This works with arbitrary lower coefficients admitting the reduction. A limitation is $D=1$, $T=z^{-3}(1+z)^6$. For $p=5l+1$, the coefficient at $m=3l$ is $\binom{18l}{9l}$, divisible by $p$ for all sufficiently large such primes by a units-digit carry. For $p=5l+3$ at $m=l$ the same happens to $\binom{6l}{3l}$ for large $p$. The small prime $13$ is an exception since $\binom{12}6\equiv1\bmod13$. A failed test does not imply vanishing.

There is also a useful case independent of these tests. If the smallest angular face containing zero has affinely independent weights, the balanced coefficient at $m=tk$ is a nonzero multinomial times $Q(u)^t$ for the nonzero product $Q$ of the weight polynomials with their primitive balancing multiplicities. Here the total denominator excess is one, so Lemma~\ref{one} gives infinitely many nonzero moments. This includes the case of a zero-dimensional minimal face.

\paragraph{Scope and checks.}
For the example in this section, a record valuation can coexist with a vanishing top coefficient modulo the prime. The general two-factor case remains open here. The exact checks for the \href{https://github.com/octonion/mathematics/blob/7fbd2116958377354f92c969f3c8dfac03f4aab4/gmc/beta/check.py}{beta identities} and the \href{https://github.com/octonion/mathematics/blob/7fbd2116958377354f92c969f3c8dfac03f4aab4/gmc/balanced/check.py}{finite differences and valuation tests} accompany the two earlier drafts consolidated in this paper. The proof of the period assertion uses no numerical evidence.

\section*{Acknowledgments and disclosure}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with mathematical arguments, literature searches, drafting, adversarial review and computational checks. The text is primarily AI-generated. Human understanding covers the statements and results. The proofs have not been independently verified by a human or formalized.
Contact: \href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}.

\begingroup
\small\raggedright

\endgroup
\end{document}